\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx,array}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,pdfstartview=FitH]{hyperref}
\pdftrailerid{}
\input glyphtounicode
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\arc}[1]{\widehat{#1}}
\title[Ptolemy's three-reflection theorem]{Ptolemy's 1,860-Year-Old Three-Reflection Theorem Is False}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25761610}{10.5281/zenodo.25761610}}
\begin{document}
\begin{abstract}
In Theorem IV.13 of his \emph{Optics} (c.~AD 160--170), Ptolemy claims that a concave spherical mirror gives three reflections whenever the circle through its center, the object and the eye cuts the mirror on both sides of the midpoint of the facing chord arc, even when the radial distances are unequal. We give a rational counterexample: the unique reflection on the facing arc is $(4/5,3/5)$, and the arc predicted to contain two reflections contains none. The entire sphere has exactly two physical reflection points. The example also satisfies A. Mark Smith's additional angular-midpoint and acute-angle restrictions, and refutes an exhaustive reading of the related classification in Ibn al-Haytham's \emph{Optics}, Book V, proposition 49. In the single-cut case of IV.15 two further examples give no reflection on the prescribed arc, one with a point on the mirror and one with that point strictly beyond it. Lean 4 verifies the IV.13 counterexample and the algebraic exclusions for IV.15. Bode (1893) and Na\d{z}\={\i}f (1943) had already identified the missing existence proof, and Smith (2006) recognized that the double cut alone was insufficient. Nevertheless, Smith's 2015 monograph and 2023 survey explicitly attribute the three-reflection conclusion to Ptolemy as a demonstrated result. We found no earlier explicit disproof of IV.13 meeting these strengthened conditions in the sources examined.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\vspace*{-1.55\baselineskip}

\section{The historical assertion}
The problem of determining reflection points on a spherical mirror is commonly known as the Ptolemy--Alhazen problem. The general algebraic solution is classical: Huygens used intersections of conics, Bode gave an extensive historical and analytic treatment \cite{Bode}, and modern formulations reduce it to a quartic \cite{FHMV,quadric}. Our subject is different: a particular geometrical test for the number and position of reflections.

Ptolemy's \emph{Optics} dates to the second century AD; Smith places its composition between AD 160 and 170 \cite[p.~3]{Ptolemy}, although the precise date is uncertain (Howard gives approximately AD 150 \cite{Howard}). Theorem IV.13 is therefore roughly 1,860 years old. In the surviving Latin \emph{Optics}, Book IV, theorems IV.10--IV.15 consider reflection from a concave mirror in a planar section \cite[pp.~182--186]{Ptolemy}. In IV.13, paragraphs 34--35 (Govi's edition, p.~104 and fig.~46 \cite{Govi}), the source and receiver $Z,H$ lie on a chord $AG$, on opposite sides of its intersection $E$ with the perpendicular radius $DB$. Here $D$ is the center, $B$ the midpoint of the facing chord arc, and $L,M$ the intersections of the rays $DZ,DH$ with that arc. Assume $ZE>EH$. The circle through $D,Z,H$ cuts $\arc{LB}$ and $\arc{BM}$ at $T,K$, respectively. The Latin asserts: \emph{Fit etiam reverberatio ex tribus locis, quamvis linea ez sit maior quam linea eh.} He next supposes the circle through $D,Z,H$ intersects each of $\arc{LB},\arc{BM}$, and states \emph{refringentur duo radii a circumferentia, quae est inter punctos b, k} (Govi, p.~104). Smith's translation of Lejeune's critical text \cite{LejeuneCritical} likewise states the three-place conclusion for $EZ>EH$ in IV.13, \S34 \cite[p.~184]{Ptolemy}. The next paragraph assigns two reflections to $\arc{BK}$ and one to $\arc{LT}$. In other words, the statement is not merely that three reflections are possible for some unequal distances: it specifies the locations and count under the stated double-cut condition. The preceding symmetric construction is not the subject of our disproof.

The argument in IV.14 excludes certain locations, but in paragraph 38 only establishes the absence of a contradiction for the assumed locations in $\arc{TL}$ and $\arc{BK}$; Smith translates the conclusion as \lq\lq the result is not impossible\rq\rq\ \cite[\S38, p.~185]{Ptolemy}. Our reading follows these specific clauses of IV.13--14, not a conjecture about the lost Greek original. Bode already observed that the existence proof and construction of the three points are absent \cite[pp.~70--71]{Bode}. Non-exclusion is not existence. We show that the missing existence result cannot hold.

\section{An exact counterexample}
Normalize the mirror to the unit circle $\mathcal S$ and use Ptolemy's notation. Let
\begin{equation}\label{eq:given}
\begin{gathered}
 D=(0,0),\quad B=(1,0),\quad E=(12/35,0),\\
 Z=(12/35,19/35),\quad H=(12/35,-16/35).
\end{gathered}
\end{equation}
Thus $ZE=19/35>16/35=EH>0$ and
\[
 |Z|^2=101/245<1,\qquad |H|^2=16/49<1.
\]
The points $Z,H$ are strictly inside the mirror and have unequal distances from $D$. Their chord is the line $x=12/35$, with the minor mirror arc facing the positive $x$-axis.

\begin{theorem}\label{thm:main}
For the configuration \eqref{eq:given}, the auxiliary circle through $D,Z,H$ intersects $\arc{LB}$ and $\arc{BM}$ strictly, at the respective points
\[
 T=(456/505,217/505),\qquad K=(24/25,-7/25).
\]
There is exactly one physical reflection on the entire right semicircle $x\geq 0$, namely
\[
 P=(4/5,3/5)\in\arc{LT}.
\]
In particular there is no reflection on $\arc{BK}$, nor anywhere on $\arc{TK}$ (the central arc through $B$ inside the auxiliary circle).
\end{theorem}

\begin{figure}[ht]
\centering
\includegraphics[width=0.70\textwidth]{mirror-geometry.pdf}
\caption{The exact counterexample in Ptolemy's notation. The dashed circle is the auxiliary circle through $D,Z,H$. The amber arc $TK$ passes through $B$ and admits no reflection; Ptolemy predicts two on $BK$. The red path $ZPH$ is the only physical reflection on the right semicircle. The dark-blue outer arcs $LT$ and $KM$ are the parts of the facing radial arc outside the auxiliary circle. The dotted radii reach $L,B,M$, and the dashed radius $DP$ is the normal at $P$.}
\label{fig:mirror}
\end{figure}

\begin{proof}[Verification of the cutting-circle hypotheses]
The unique circle through $D,Z,H$ has equation
\begin{equation}\label{eq:aux}
 \mathcal C:\quad x^2+y^2=\frac{16}{15}x+\frac{3}{35}y.
\end{equation}
Indeed, the constant term vanishes at $D$, and substitution of $Z,H$ gives the two coefficients uniquely. Intersecting with $\mathcal S$ yields the line $16x/15+3y/35=1$ and the two rational points $T,K$ above; direct substitution verifies both. As they are distinct, a line meets the circle in no other points.

The endpoints $L=Z/|Z|$ and $M=H/|H|$ are on the upper and lower halves of the minor chord arc. Both $T,K$ have $x>12/35$; also $T_y>0>K_y$. The strict inequalities
\[
 19T_x-12T_y=12>0,\qquad 16K_x+12K_y=12>0
\]
show that $T$ lies between $L,B$ and $K$ between $B,M$. This is precisely the asymmetric cutting-circle case of IV.13, not a tangency or a limiting case. The disk of $\mathcal C$ cuts the unit circle along the central arc $\arc{TK}$ containing $B$, since the linear form on the right of \eqref{eq:aux} exceeds $1$ at $B$.
\end{proof}

\section{Proof of reflection uniqueness}
For a point $Q=(x,y)\in\mathcal S$, define the normal $n=(x,y)$ and tangent $\tau=(-y,x)$. Put $\mathbf u=35(Z-Q)$ and $\mathbf v=35(H-Q)$. The equal-angle reflection law with the physical orientation is exactly
\begin{equation}\label{eq:reflection}
 \mathbf v=k\bigl(-\mathbf u+2(\mathbf u\cdot n)n\bigr),\qquad k>0.
\end{equation}
Both ray vectors are nonzero, since the endpoints are strictly inside the circle. This form requires a positive multiple of the reflected incoming direction; an equality of squared angles alone would not suffice. The reflection rule is reversible under interchange of source and receiver.

The normal and tangent components of the ray vectors are
\[
\begin{array}{ll}
 r_Z=12x+19y-35,&s_Z=19x-12y,\\
 r_H=12x-16y-35,&s_H=-16x-12y.
\end{array}
\]
Equation \eqref{eq:reflection} implies $r_H=kr_Z$ and $s_H=-ks_Z$. Elimination of $k$ shows that any reflection must satisfy
\begin{equation}\label{eq:F}
 F(x,y):=36(x^2-y^2)-896xy-105x+840y=0,
\end{equation}
because $F=r_Zs_H+r_Hs_Z$. Conversely, since both endpoints are strictly inside $\mathcal S$, $r_Z,r_H<0$ (indeed $r_Z\le-4$ and $r_H\le-7$). If $F=0$, then $k=r_H/r_Z>0$ gives $r_H=kr_Z$ and $s_H=-ks_Z$. Equality of both components in the orthonormal frame $(n,\tau)$ proves \eqref{eq:reflection}. Thus there are no spurious roots of $F$ on the circle.

\begin{lemma}\label{lem:factor}
On $x^2+y^2=1$ one has the identity
\begin{equation}\label{eq:factor}
 4(1+x)^2F(x,y)=(3y-1-x)C(1+x,y),
\end{equation}
where
\[
 C(u,v)=47v^3+1173uv^2+319u^2v+69u^3.
\]
If $u>0$ and $v\geq-u$, then $C(u,v)>0$.
\end{lemma}
\begin{proof}
The identity follows by expansion and substitution of $x^2+y^2=1$. For positivity write
\[
 C(u,v)=47v^2(v+u)+u\bigl(1126v^2+319uv+69u^2\bigr).
\]
The first summand is nonnegative, whereas the quadratic factor in the second is strictly positive:
\[
 4504\bigl(1126v^2+319uv+69u^2\bigr)
 =(2252v+319u)^2+209015u^2>0.
\]
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
For $x\geq0$ on the unit circle, put $u=1+x$ and $v=y$. Then $u\geq1$, $v\geq-1\geq-u$, and Lemma \ref{lem:factor} excludes $C(u,v)=0$. Thus \eqref{eq:F} requires $3y=1+x$. The unit-circle equation now reduces to
\[
 (x+1)(5x-4)=0.
\]
Only $x=4/5$ is admissible; consequently $y=3/5$. At this point the ray vectors in \eqref{eq:reflection} are $(-16,-2)$ and $(-16,-37)$ respectively, with $\mathbf u\cdot n=-14$. Directly,
\[
 -\mathbf u+2(\mathbf u\cdot n)n=(-32/5,-74/5),\qquad
 \mathbf v=\frac52(-32/5,-74/5).
\]
Thus $P$ is a physical reflection, not merely a root of the elimination polynomial.

In particular, $\arc{LM}\subset\arc{AG}\subset\{x>0\}$, where $\arc{AG}$ is the minor chord arc. Since $19P_x-12P_y=8>0$ and $T_xP_y-T_yP_x>0$, the point $P$ is strictly on $\arc{LT}$. Moreover,
\[
 \frac{16}{15}P_x+\frac{3}{35}P_y=\frac{19}{21}<1.
\]
So $P$ is outside $\mathcal C$. Since $\arc{BK}$ and the entire $\arc{TK}$ lie on the right semicircle and exclude $P$, neither contains a reflection point.
\end{proof}

\section{Exactly two reflections on the sphere}
The theorem already disproves the count on the facing arc. We establish the exact count on the entire sphere, excluding a rescue by reinterpreting the historical count globally.

\begin{theorem}\label{thm:global}
For the same two points, the entire spherical mirror admits exactly two physical reflection points, one of which is $(4/5,3/5,0)$. The other has negative first coordinate.
\end{theorem}
\begin{proof}
First consider the whole unit circle. The point $(-1,0)$ gives $F=141\neq0$. Every other point has $1+x>0$, and the coordinate $t=y/(1+x)$ determines it uniquely, since
\[
 x=\frac{1-t^2}{1+t^2},\qquad y=\frac{2t}{1+t^2}.
\]
The factor $3y-1-x$ of \eqref{eq:factor} gives only $P$. The other factor, divided by $(1+x)^3$, is the cubic
\[
 C(1,t)=47t^3+1173t^2+319t+69.
\]
For $t\geq-1$ it is positive by Lemma \ref{lem:factor}. For $t<-1$ put $w=-t$ and
\[
 g(w)=-47w^3+1173w^2-319w+69.
\]
If $1<w\leq17$, then
\[
 g(w)=w^2(1173-47w)-319w+69
 \geq374w^2-319w+69>0.
\]
Finally
\[
 g(17+z)=g(17)-1186z-1224z^2-47z^3,
\]
which is strictly decreasing for $z>0$. Hence the cubic has at most one real root. Since $g(24)=18333>0$ and $g(25)=-9156<0$, the intermediate value theorem gives precisely one root $w_0\in(24,25)$. Its stereographic coordinate $t=-w_0$ gives a second circle point with $x<0$. The factorization \eqref{eq:factor} shows that it satisfies $F=0$, so by the converse in Section 3 it is physical. We have exactly two planar reflections.

For a spherical mirror, write a candidate point as $Q=(x,y,h)$ and append zero third coordinates to $Z,H$. On $|Q|=1$ the normal dot product is still $r_Z=12x+19y-35$. If \eqref{eq:reflection} holds in three dimensions with $h\ne0$, the third coordinate gives $-35=k(35+2r_Z)$. Substituting this into the first coordinate yields $12=-12k$, contradicting $k>0$. Therefore $h=0$. Conversely, each planar reflection is a spherical reflection with third coordinate zero, so the exact planar count is also the spherical count.
\end{proof}

\section{Ibn al-Haytham's treatment}
Ibn al-Haytham substantially extended the mathematical study of spherical reflection in Book V of the \emph{Kit\=ab al-Man\=a\d{z}ir}. In the medieval Latin version, \emph{De aspectibus}, proposition 49, paragraphs 2.478--2.483, considers the auxiliary circle through the mirror center and the two given interior points \cite[Latin p.~174; translation pp.~473--474]{Alhacen}. When this circle cuts the facing arc between the two radial directions twice, the classification assigns one or two reflections to the central arc between the intersections and one reflection to the two outer pieces taken together. The resulting count is two or three on the facing arc, and three or four on the entire sphere. The parallel Arabic text, in Sabra's critical edition, Book V, chapter 2, paragraphs 288--289, pp.~365--366 \cite{Arabic}, likewise describes the two-intersection and one-intersection configurations, assigns the potential pair to the central arc, and gives two or three on the facing sector and three or four including the opposite sector. Its language of possibility, as in the Latin, must be read with care.

Theorem \ref{thm:main} gives zero on precisely that central arc and exactly one on the full facing arc. Theorem \ref{thm:global} additionally gives exactly two on the entire sphere. It is important to distinguish this failure of the classification from the true observation that three or four reflections can occur for other configurations. The Latin uses the modal \emph{poterit} and, in \S2.480, \emph{forsitan ab uno puncto tantum, forsitan a duobus} (possibly from one point only, possibly from two). The Arabic uses formulations of possibility (\emph{qad ya\d{s}i\d{h}\d{h}}); our conclusion concerns the classification as a complete enumeration for the stated geometric case, not a purely existential assertion. In particular, \S2.486 of the Latin version separately summarizes the unequal-distance cases as \emph{aliquando ab uno puncto tantum, aliquando a duobus, aliquando a tribus, aliquando a quatuor} (one, two, three, or four points, on different occasions); our total count of two is consistent with that broader summary. We do not dispute the validity of every conditional construction in propositions 45--48 or deny the possibility of three or four reflections in other configurations.

Smith's critical introduction identifies two additional conditions in the intended reading of proposition 45: the circle must cut the facing arc on opposite sides of its angular midpoint, and the segments from that midpoint to the two given points must make acute angles with the segments $ZD,HD$ directed toward the center \cite[pp.~xlii--xliv]{Alhacen}. The same counterexample satisfies these stronger restrictions.

\begin{theorem}\label{thm:acute}
Let $X$ be the midpoint of the facing arc $\arc{LM}$ (the angular bisector of $\angle ZDH$), distinct from Ptolemy's chord-arc midpoint $B$. Then $X$ is strictly between $T$ and $K$, and both angles with the inward radial segments $\angle DZX$ and $\angle DHX$ are acute.
\end{theorem}
\begin{proof}
Write $s=\sqrt{505}$, so $22<s<23$. The sum of the radial unit vectors is proportional to
\[
 U=(60+3s,\ 95-4s)
\]
with the sum equal to $U/(5s)$. Therefore $X=U/|U|$. Since $U_x>126$ and $3<U_y<7$, the direction of $X$ lies strictly between $B$ and $T$ (whose slope is $217/456$), and hence between $K$ and $T$.

Let $\theta$ be half the angle between the two radial directions. Their dot product is $-8/s$, so
\[
 \cos^2\theta=\frac{1-8/s}{2}<\frac{16}{49},
\]
the strict inequality being equivalent to $17s<392$, which follows from $s<23$. Both $|H|=4/7$ and $|Z|=s/35>4/7$ exceed $\cos\theta\geq0$. For each $V\in\{Z,H\}$,
\[
 (X-V)\cdot(-V)=|V|\bigl(|V|-\cos\theta\bigr)>0.
\]
This proves the two acute-angle conditions.
\end{proof}

Thus the example is not manufactured by dropping a plausible implicit condition of the medieval argument. It satisfies the stronger conditions singled out in the modern reconstruction as well.

\section{Why the symmetric criterion fails under asymmetry}
The correct symmetric construction explains why the proposed test was plausible. With equal radial distances and $Z=(a,b)$, $H=(a,-b)$, the unscaled numerator of the reflection equation is
\[
 2y\{a-(a^2+b^2)x\}.
\]
Apart from the axial points, reflection occurs on $x=a/(a^2+b^2)$, exactly the intersection line of the auxiliary circle with the unit mirror. Hence the secants give the extra pair in this symmetric configuration.

For unequal radial distances, rotate coordinates so that the two points are at polar angles $\theta,-\theta$, with radii $0<r_2<r_1<1$ and $0<\theta<\pi/2$. For a mirror point at polar angle $\phi$, the normal and tangent components, as in Section 3, give the equivalent equation
\[
 \sin\phi\cos\phi=\alpha\sin\phi-\beta\cos\phi,
 \qquad
 \alpha=\frac{(r_1+r_2)\cos\theta}{2r_1r_2},\quad
 \beta=\frac{(r_1-r_2)\sin\theta}{2r_1r_2}.
\]
Both coefficients are positive.

\begin{proposition}\label{prop:count}
For these interior points let $S=\alpha^{2/3}+\beta^{2/3}$. There are three distinct reflections on the facing radial arc precisely when
\begin{equation}\label{eq:astroid}
 \alpha^{2/3}+\beta^{2/3}<1.
\end{equation}
For $S=1$ there are two distinct facing reflections, one double. For $S>1$ there is just one. In every case the opposite radial arc contributes exactly one further reflection.
\end{proposition}
\begin{proof}
None of the coordinate-axis points solves the equation. Dividing by $\sin\phi\cos\phi$ gives
\[
 \frac{\alpha}{\cos\phi}-\frac{\beta}{\sin\phi}=1.
\]
In quadrant I the left side increases strictly from $-\infty$ to $+\infty$; in quadrant III it decreases strictly from $+\infty$ to $-\infty$. Each yields one simple solution. In quadrant II the expression is negative. In quadrant IV write $\psi=-\phi\in(0,\pi/2)$. Here the expression is $\alpha\sec\psi+\beta\csc\psi$. It tends to $+\infty$ at both endpoints and its derivative has the sign of $\alpha\sin^3\psi-\beta\cos^3\psi$, which changes sign exactly once. Its minimum, attained at $\tan^3\psi=\beta/\alpha$, is $(\alpha^{2/3}+\beta^{2/3})^{3/2}$. The derivative changes from negative to positive at a simple zero, so the minimum is nondegenerate. Thus quadrant IV contributes two simple roots, one double root, or no root according as $S<1$, $S=1$, or $S>1$.

On the two open side arcs separating the facing and opposite radial arcs, the tangent components have the same strict sign and the normal components are negative. At $\phi=\pm\theta,\pi\pm\theta$ exactly one tangent component vanishes, since $\sin(2\theta)\ne0$. Hence the reflection equation excludes the side arcs and all four endpoints. The quadrant III solution belongs to the opposite radial arc, and the solutions in quadrants I and IV belong to the facing arc. The normal components are negative for interior endpoints, so all these solutions represent physical reflections. The same planar count applies to the sphere for noncollinear radial directions: the reflection law forces the mirror point to lie in their span. Indeed, in unscaled coordinates the reflection rule rearranges to $H+kZ=(1+k+2k(Z-Q)\cdot Q)Q$ with $k>0$. If $Q$ has a nonzero perpendicular component, the coefficient on the right must vanish, implying $H=-kZ$, contrary to noncollinearity.
\end{proof}

In the limiting equal-radius case $\beta=0$, equation \eqref{eq:astroid} becomes $r_1>\cos\theta$, precisely the nondegenerate cutting-circle condition. When the radii differ, the extra positive term is essential. Our exact counterexample gives $\alpha^{2/3}+\beta^{2/3}>1$ (approximately $1.143$); strict circle cuts and the strict inequality persist under sufficiently small asymmetric perturbations. Thus failure is not an isolated degeneracy, but occurs on an open set. The additional term explains why the symmetric test can overcount reflections when the radii differ.

Drexler and Gander \cite[Section~3]{DrexlerGander} obtained the two-versus-four boundary analytically following earlier work on circular billiards \cite{Waldvogel}. Proposition~\ref{prop:count} expresses this known boundary in the coordinates of the historical problem.

\section{The single cut in Theorem IV.15}
In IV.15, \S39, $Z$ reaches $A$ or continues beyond it along $EA$. The auxiliary circle cuts only the lower of the two designated arcs, and the upper arc $\arc{TL}$ is set aside. Govi prints \emph{erunt ex duobus locis tantum inter b et k} \cite[p.~105, fig.~47]{Govi}. Smith says the reflections \lq\lq will occur only from two places between B and K\rq\rq\ \cite[pp.~185--186, fig.~IV.12]{Ptolemy}. In footnote 27 on p.~186 he explicitly infers existence somewhere on $\arc{BK}$ by excluding the alternatives. His later guided study reproduces the passage \cite[p.~91, fig.~3.18]{Smith1999}. We test this existence inference. A reading that asserts only an upper bound of two would survive the following examples.

\begin{proposition}\label{prop:single}
With $D=(0,0)$ and $B=(1,0)$, neither of the following configurations admits any reflection on the closed arc $\arc{BK}$.
\[
\begin{array}{c|cc}
 & Z & H\\ \hline
 Z=A &(3/5,4/5)&(3/5,-1/2)\\
 Z\text{ beyond }A &(1/2,1)&(1/2,-1/2).
\end{array}
\]
Both satisfy the single-cut geometry of IV.15.
\end{proposition}
\begin{proof}
Write $Z=(a,b)$ and $H=(a,-c)$. Then $A=(a,\sqrt{1-a^2})$ and $M=H/|H|$. Put $u=-\tan(\phi/2)$, now measuring the angle from $DB$, and write
\[
 Q=(X,Y)/d,\qquad X=1-u^2,\quad Y=-2u,\quad d=1+u^2.
\]
The lower right quadrant corresponds to $0\le u\le1$. The auxiliary circle is $x^2+y^2=(a+bc/a)x+(b-c)y$. At $Q$ the sign of
\[
 W=(a+bc/a)X+(b-c)Y-d
\]
distinguishes its interior ($W>0$) from its exterior. In the two rows respectively,
\[
 W_1=(1+2u)(4-17u)/15,\qquad W_2=(1-2u-5u^2)/2.
\]
In the first row the upper intersection is $A=L$ itself ($u=-1/2$). In the second row $A$ has $u=-1/\sqrt3$, strictly between the two roots $(-1\pm\sqrt6)/5$ of $W_2$. Thus the open upper chord arc lies inside the auxiliary circle in both rows. In the second row the auxiliary disk contains $L$ strictly because $L$ lies between $D$ and $Z$. Hence no upper cut occurs between $B$ and $L$. In each row $W$ is positive at $B$ and negative at $M$ because $|H|<1$. Its unique positive root therefore gives a strict cut $K$ on $\arc{BM}$. The arc $\arc{BK}$ corresponds to $0\le u\le4/17$ or $0\le u\le(\sqrt6-1)/5$, respectively.

For an endpoint $(a,b)$ the scaled normal and tangent components are $R_b=aX+bY-d$ and $T_b=bX-aY$. A reflection requires $N=R_bT_{-c}+R_{-c}T_b=0$, even without the interior-point assumption. Direct expansion yields
\[
\begin{aligned}
 -25N_1&=(1+2u)(3-22u+71u^2-6u^3),\\
 -4N_2&=(1-2u)^2+u^2\{2+u(20-3u)\}.
\end{aligned}
\]
On $[0,1]$ the first cubic is at least $65u^2-22u+3=((65u-11)^2+74)/65>0$. The second expression is positive also, since its two nonnegative terms cannot vanish together. This excludes even a single reflection throughout the lower right quadrant. The second row avoids coincidence of a given point with the mirror. Neither argument uses an assumption about whether a ray from an external point is obstructed elsewhere.
\end{proof}

\section{Novelty and scope}
Bode \cite[pp.~70--71]{Bode} noticed Ptolemy's unproved assertion; his assessment of the general concave-mirror treatment of Alhazen is explicit: \emph{h\"ochst verworren, unklar und oft falsch} (highly confused, unclear, and often wrong; p.~76). In the same work (p.~89) he distinguishes two, three and four intersections for two interior points using the Huygens hyperbola. Lejeune \cite[p.~73]{Lejeune} likewise expressed doubts about whether all the cases of Ptolemy's concave-mirror argument had been rigorously resolved. Neither passage provides a counterexample satisfying the specific cutting-circle hypotheses.

A particularly pertinent earlier criticism is Mu\d{s}\d{t}af\=a Na\d{z}\={\i}f's Arabic study of Ibn al-Haytham \cite[vol.~II, \S132, pp.~489--490]{Nazif}. He distinguishes the successful symmetric construction from the unequal-distance case, where in his assessment Ptolemy established only that a reflection in a certain arc did not lead to a contradiction, neither determining the points nor establishing that three reflections could exist. He credits Bode for the historical discussion. This is clear prior recognition of the precise existence gap; it is not an explicit example satisfying IV.13's hypotheses for which the claimed count is impossible.

We also examined the optical section of Ibn al-Haytham's \emph{Doubts Concerning Ptolemy} in the 2022 Arabic--Turkish edition \cite[Turkish pp.~127--130; Arabic pp.~196--200]{Doubts}. Its mirror criticism concerns image distortion in convex mirrors, not the concave-mirror count in IV.13. Thus that separate critique is not evidence of a prior disproof of the theorem at issue here.

Sabra \cite[pp.~313--315]{Sabra} distinguishes Ibn al-Haytham's particular constructions from later generalized solutions and discusses the piecemeal approach. Smith's 2006 introduction explicitly notes that a double cut is \lq\lq not enough by itself\rq\rq\ to guarantee three reflections; he adds a restriction locating the second cut beyond the angular midpoint \cite[p.~lxxiii]{Alhacen}. Yet on the same page, in his discussion of Ptolemy IV.12--13, he assigns two reflections to $BK$ and one to $LT$ when the two cuts straddle the midpoint. Theorem~\ref{thm:acute} shows that our example satisfies even the angular-midpoint and acute-angle conditions used in Smith's reconstruction, not simply that two intersections by themselves are insufficient. Modern quartic treatments \cite{FHMV,quadric} supply general methods for counting and locating reflection points; this article does not claim novelty for those methods or for the existence of two-point configurations in general.

\medskip\noindent\textbf{Persistence of the error in modern scholarship.}
In his 1999 source-based guided study, Smith reproduces IV.13 with its two-plus-one allocation, then discusses fewer reflections in other configurations \cite[pp.~90--92, figs.~3.17--3.18]{Smith1999}. His discussion does not identify the strict double-cut case as false. More decisively, in \emph{From Sight to Light} (2015), p.~102, referring to fig.~3.7a, Smith states the three-reflection implication when the intersections flank the midpoint and describes the two-plus-one allocation as something that Ptolemy proves \cite{Smith2015}. In that diagram's notation the roles of the two given points are interchanged relative to ours; reciprocity of reflection makes this immaterial. The counterexample therefore falsifies the implication reported there, as well as IV.13 itself.

In the July 2023 revision of \emph{Optics to the Time of Kepler}, Smith \cite[p.~30, fig.~16]{SmithSurvey} introduces the specific cutting-circle criterion with the words \lq\lq As Ptolemy had already demonstrated,\rq\rq\ and then reports that, if the circle through $H,C,Z$ extends beyond $A$ and intersects the mirror at $T,K$, two reflections occur on the arc $AK$ and a third on the outer upper arc. Smith's $A,C$ correspond to our $B,D$, respectively; these are exactly the cutting-circle conditions at issue in IV.13. In Theorem~\ref{thm:main}, both intersections are strict, yet $\arc{BK}$ (Smith's $\arc{AK}$) contains no reflection at all. Smith also describes an additional reflection on the opposite arc; our whole-sphere count (Theorem~\ref{thm:global}) rules out the resulting count of four in this configuration. Thus the 2023 survey presents as established the very geometrical implication disproved here. Its persistence in a modern specialist account is evidence of the historical relevance of the correction.

Mihas \cite{Mihas2002,Mihas2008,Mihas2012} also discusses cases with fewer reflection points: the 2002 paper uses educational software to exhibit one or three on the facing sector, and the later papers attribute varying counts to Ptolemy's general analysis. These observations are not new here. In the texts examined, Mihas does not establish that the one-point case can occur when both of Ptolemy's specified auxiliary-circle intersections exist, or identify IV.13 as false. That simultaneous geometry and its exact disproof, rather than the mere variability of reflection counts, is the contribution of this note.

\medskip\noindent\textbf{Priority of the explicit disproof.}
To our knowledge, the present example is the first explicit disproof of IV.13 satisfying both the stated double-cut hypotheses and Smith's additional midpoint and acute-angle restrictions. The priority claimed is the explicit falsification of the implication, not the recognition of its missing proof (Bode and Na\d{z}\={\i}f), the insufficiency of the double cut alone (Smith 2006), or the classical general solution and count. 

Raynaud \cite{Raynaud} discusses the range of counts and abridgments in the Latin tradition. Our comparison uses Govi's Latin and Smith's translation for Ptolemy, and Sabra's Arabic text alongside the medieval Latin for Ibn al-Haytham.

\section{Formal verification and reproducibility}
The companion ZIP (DOI \href{https://doi.org/10.5281/zenodo.25761610}{10.5281/zenodo.25761610}) contains three Lean 4.28.0 files for the proofs. The core module \texttt{Ptolemy.lean} establishes the IV.13 counterexample. Using Mathlib 4.28.0, \texttt{RealExtension.lean} proves the exact count on the real sphere and \texttt{SingleCut.lean} verifies the algebra for IV.15. The archive includes build and axiom-audit scripts and is also embedded in the PDF. The core arithmetic is over an arbitrary linearly ordered field. The main definitions encode the actual vector reflection rule, the mirror and auxiliary circle, and the elimination polynomial. No numerical angle comparisons, floating-point approximations, root enumerators, or unproved assumptions about the arithmetic enter the proof.

\begin{table}[!ht]
\renewcommand{\arraystretch}{1.08}
\centering\small
\caption{Formal verification of the counterexamples.}
\label{tab:lean}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38\linewidth}>{\raggedright\arraybackslash}p{0.55\linewidth}@{}}
\toprule
Mathematical result & Lean declaration (\texttt{Ptolemy} unless indicated)\\
\midrule
Geometry and both secants & \texttt{configurations}, \texttt{auxiliary\_intersections}, \texttt{auxiliary\_coefficients}\\
Reflection implies polynomial & \texttt{ray\_necessary}\\
Factorization and positivity & \texttt{factor}, \texttt{cub\_pos}\\
Exact existence, uniqueness, arc exclusion & \texttt{exact\_reflection}, \texttt{unique\_reflection}, \texttt{arc\_counterexample}\\
Acute-angle inequalities & \texttt{bisector\_bounds}, \texttt{acute\_condition}, \texttt{actual\_bisector\_acute}\\
At most one other circle point & \texttt{cubic\_root\_unique}, \texttt{at\_most\_one\_other}\\
Three-dimensional reduction and bound & \texttt{normal3}, \texttt{planar}, \texttt{sphere\_at\_most\_one\_other}\\
Exact count over the reals & \texttt{root\_bracket\_real}, \texttt{real\_poly\_sufficient}, \texttt{exactly\_two\_sphere\_real}\\
IV.15 algebra (\texttt{SingleCut}) & \texttt{necessary}, \texttt{secants}, \texttt{boundary}, \texttt{exterior}\\
\bottomrule
\end{tabular}
\end{table}
All 33 declarations passed the Lean kernel and axiom audits (24 core, five real-extension and four single-cut results). The only axioms used are propositional extensionality, classical choice and quotient soundness. For IV.13 the proofs include the real root bracket, the reflection converse and the acute-angle inequalities. For IV.15, \texttt{SingleCut.lean} checks the secant identities and excludes the component law on $[0,1]$. The arc interpretations, Proposition~\ref{prop:count} and historical analysis are given in the text. The archive includes build logs and independent symbolic checks.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}